\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.09in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{19,58,78}
\definecolor{teal}{RGB}{0,93,98}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Cycles of random progression-destroying permutations},
 pdfauthor={Christopher D. Long}}
\newtheorem{thm}{Theorem}

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\law}{\mathcal L}
\newcommand{\ind}{\mathbf 1}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\Pois}{\mathrm{Pois}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\righth}{\ \Longrightarrow\ }
\newcommand{\HH}{\mathcal H}
\newcommand{\GG}{\mathcal G}
\newcommand{\FF}{\mathcal F}
\newcommand{\shortc}{C_{\le b}}
\newcommand{\Zz}{Z^{(z)}}
\newcommand{\papersection}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Cycles of random progression-destroying\\[3pt]
permutations on \(\boldsymbol{(\Z/4\Z)^r}\)\par}
\vspace{10pt}
{\large Christopher D. Long}\par
\vspace{3pt}
{\small 25 December 2026}
\end{center}
\begin{abstract}
Let $n=2^r$. For a uniform progression-destroying permutation of
$(\mathbb{Z}/4\mathbb{Z})^r$, the ranked cycle lengths divided by $n^2$
converge in distribution in $\ell^1$ to the Poisson--Dirichlet law
with parameter one, independently of the limiting Poisson counts at fixed
lengths. Cutting at one coset leaves paths joined by a uniform permutation.
For any union of $m<n$ cosets of the subgroup of elements killed by two,
the entire sequence of counts of cycles contained in that union is within
$O(1/n)$ in total variation of independent Poisson variables with means
$(m/n)^j/j$ at lengths $j\ge1$. This rate is sharp for $m=n-1$.
We obtain a second independent Poisson--Dirichlet partition from the cycles
missing one coset and a central limit theorem for the total cycle count.
A separate proof by balancing vertex visits extends the joint limit to
regular directed graphs of degree at least $(1/2+\varepsilon)n$ under a trace condition.
\end{abstract}

\papersection{The cycle law}
Set $G=(\Z/4\Z)^r$, $H=2G=G[2]$, $n=2^r$ and $N=n^2$.
A three-term arithmetic progression is an ordered triple $(x,y,z)$ with
$x+z=2y$. We allow $x=z$ and exclude only constant triples. A permutation
destroys progressions if it carries no nonconstant progression to a
progression. Let $F$ be uniform among all such permutations of $G$.

Write $C_j$ for the number of $j$-cycles of $F$, $K=\sum_j C_j$, and
$P=(L_1/N,L_2/N,\ldots)$ for its ranked cycle lengths, padded with zeros.
Here $L_1\ge L_2\ge\cdots$ are the cycle lengths. All ranked sequences use the $\ell^1$ metric. Put $\shortc=(C_1,\ldots,C_b)$ and likewise for other vectors. We write $\PD(1)$ for the
law of the decreasing rearrangement of the stick lengths
$U_i\prod_{k<i}(1-U_k)$, with the $U_i$ independent and uniform on $(0,1)$.

\begin{thm}[Joint cycle law]\label{main}
Let $Z_j$, $j\ge1$, be independent with $Z_j\sim\Pois(1/j)$, and let
$Q\sim\PD(1)$ be independent of the sequence. For each fixed $b$,
\[
             (C_1,\ldots,C_b,P)\righth (Z_1,\ldots,Z_b,Q)
             \qquad (r\to\infty).
\]
For $1\le b\le n$ there is a coupling with the same independent targets in which
\begin{equation}\label{jointbound}
 \Prb\{\shortc\ne Z_{\le b}\}=O(b/n),\qquad
 \E\|P-Q\|_1=O((1+\log n)/n).
\end{equation}
In particular the count comparison holds simultaneously through any $b=o(n)$.
\end{thm}

Axiom Math \cite[Lemma 10.2]{axiom} gives the structural criterion used
here. Its Theorem 12.38 gives exactly $n$ fixed points for every destroying
\emph{involution} in this group. Under uniform sampling from the full
class we obtain $C_1\sim\Bin(n,1/n)$. The cycle law is a follow-up
question to the classification. The open problems in \cite[\S13]{axiom}
concern other aspects of avoidance, enumeration and involutions.

\papersection{From cosets to random paths}
\subsection*{The finite model}
Index the cosets of $H$ by $B_1,\ldots,B_n$. Axiom's two transversal
conditions coincide here because $2G=G[2]$. The criterion is
\begin{equation}\label{table}
          |\{x\in B_i:F(x)\in B_j\}|=1 \qquad(1\le i,j\le n).
\end{equation}
Indeed, two graph points in the same block $B_i\times B_j$ would give a
preserved triple with repeated endpoints. The graph has $n^2$ points, so
each block must occur once. Conversely, the endpoints of a progression
are congruent modulo $2G$. If its image is a progression too,
\eqref{table} forces the endpoints to coincide. The midpoint then differs
from that endpoint by an element of $G[2]$ in both coordinates, proving
constancy.

Take the complete directed graph on $[n]$, with one arc $(i,j)$ for each
ordered pair, loops included. Identify $x\in B_i$ with $(i,j)$ when
$F(x)\in B_j$. The successor of $(i,j)$ has the form
\begin{equation}\label{routing}
                    (i,j)\longmapsto(j,\sigma_j(i)).
\end{equation}
Each $\sigma_j$ is a bijection of $[n]$. Conversely, choose a labeling
of the $n$ outgoing arcs at each vertex by the points of its coset, and
choose the $n$ bijections in \eqref{routing}. Conjugating the successor map
by the labeling gives a unique $F$. Thus there are $(n!)^{2n}$ choices,
and uniform sampling makes the $n$ local bijections independent uniform
permutations. Only a loop can be fixed, independently with probability
$1/n$ at each vertex. The following arguments apply to every integer
$n\ge2$ in the graph model.

\paragraph{Related work.}
Equation \eqref{table} specifies a Young-subgroup double coset with
all-ones contingency table. Kulik \cite[Theorem 3.1]{kulik} gives the
transition-system correspondence for general tables. Paguyo \cite[\S8.2]{paguyo}
discusses cycle statistics in fixed double cosets. Formula \eqref{routing}
also describes an invertible shift register of width two on a growing
alphabet. Arratia, Canfield and Hales \cite{ach} study growing width on
a binary alphabet, the regime related to the Thorp shuffle \cite{thorp}.
The path method below is related to vertex splitting for random embeddings
\cite{loth} and to weighted paths for Luce permutations
\cite{luce,peeling}. The estimates here use the complete directed graph.
We draw no new conclusion for Thorp or Luce permutations.

The comparison law in Theorem~\ref{all} is the length distribution of a
Poisson ensemble of discrete loops with transition matrix $J_m/n$, where
$J_m$ is the all-ones matrix. Indeed the intensity at length $j$ is
$\tr((J_m/n)^j)/j$, by summing rooted words with weight $n^{-j}/j$.
For the broader connection between Markov loops, networks and splitting
excursions see Le Jan \cite{lj,lj2}. Here the graph and its arc
multiplicities are fixed. The task is to control the error incurred by
replacing the resulting dependent counts by this Poisson law.

\subsection*{Cutting one coset}
Fix $v\in[n]$ and reveal the bijections at all vertices except $v$.
Write $\FF$ for this information. The arcs now form closed cycles avoiding
$v$ and $n$ paths from $v$ back to $v$, the loop at $v$ being a path of
length one. Indeed only arcs starting at $v$ lack predecessors, and only
arcs ending there lack successors. Let $w_i$ be the number of arcs on the
path starting with $(v,i)$. Put
\[
          W=\sum_i w_i,\qquad D=N-W,\qquad S_2=\sum_i w_i^2.
\]
The bijection from starts to ends is known. Composing it with the remaining
uniform bijection at $v$ gives a uniform permutation $T$ of the $n$ paths,
independent of $\FF$. Each cycle $B$ of $T$ contributes a cycle of $F$
of length $w(B)=\sum_{i\in B}w_i$. In particular $T$ describes the first
returns to $B_v$ in the outgoing-arc labels. Every cycle of $F$ meeting $B_v$ is counted once by $T$.

\begin{lem}[Path estimates]\label{paths}
We have $\E D\le n-1$ and $\E S_2\le 2n^3$.
\end{lem}
\begin{proof}
Fix an internal arc $e=(a,b)$ with $a,b\ne v$. Precompose the local
bijection at $b$ with the transposition of incoming arcs $e,(v,b)$ and
postcompose the one at $a$ with the transposition of outgoing arcs
$e,(a,v)$. This preserves the uniform law, including when $a=b$.
If $e$ was on a closed cycle avoiding $v$, the modified path from $(v,b)$
runs through the old cycle with $e$ removed and ends at $(a,v)$.
For fixed $b$ the possible ends are mutually exclusive. Summing the
probability bound over $a$ and then $b$ gives $\E D\le n-1$.

Start from a uniformly chosen outgoing arc of $v$ and expose just its
path. The initial arc returns immediately with probability $1/n$.
At every subsequent step, the current vertex still has its arc to $v$
available, and the next output is uniform among at most $n$ unused arcs.
The length is therefore stochastically dominated by a geometric variable
of parameter $1/n$ on $\{1,2,\ldots\}$. Its second moment is $2n^2-n$.
Averaging over the starting arc proves the second bound.
\end{proof}

\papersection{A direct proof of the joint limit}
The next lemma uses the weighted prefix construction of
\cite[Lemma 10.3]{luce}. A variance bound for a random subset gives a
scale-invariant estimate suitable for paths of mean length about $n$. For couplings in the unweighted case see \cite{abt}.
Write $H_n=\sum_{j=1}^n1/j$.
\begin{lem}[Weighted cycle lengths]\label{weighted}
For deterministic positive weights $w_i$ and uniform $T\in S_n$,
the ranked list of $w(B)/W$ over cycles $B$ of $T$ can be coupled with
$Q\sim\PD(1)$ at expected $\ell^1$ distance at most $4H_n S_2/W^2$.
\end{lem}
\begin{proof}
Choose a cycle by picking a label proportionally to its weight. A
specified $k$-set $B$ is chosen with probability
$w(B)/(Wk\binom nk)$, leaving a uniform permutation of the remainder.
This is also the law of the shortest prefix of a fresh uniform ordering
with weight at least $UW$, for independent uniform $U$. Indeed the first
$k$ labels must form $B$ and the cut must fall in the last label, which
before the cut is uniform in $B$. Repeat on the remaining labels.

Couple the cuts with the same uniforms in continuous stick breaking,
starting at mass $W$. Given a chosen set $B$, the last label has law
$w_i/w(B)$ on $B$, and the cut is uniform within it. The expected
overshoot is therefore $\sum_{i\in B}w_i^2/(2w(B))$. The total absolute
error is at most twice the sum of the overshoots. Indeed if the current
ideal residual exceeds the actual residual by $d\ge0$ and the overshoot
is $a$, the next discrepancy is $(1-U)d+a$ and the current piece error
is at most $Ud+a$. Sum these inequalities, continuing with zero actual
mass after exhaustion. Sorting can only decrease the distance.

For a uniform $k$-subset $B$ put $Y=w(B)$, $\mu=kW/n$ and
$V=\sum_{i\in B}w_i^2$. Sampling without replacement gives
$\operatorname{Var}Y\le kS_2/n$. Since $V/Y\le Y$,
\[
 \E(V/Y)\le \frac{2\E V}{\mu}
       +\frac{\mu}{2}\Prb(Y<\mu/2)
 \le \frac{2S_2}{W}+\frac{2\operatorname{Var}Y}{\mu}
 \le \frac{4S_2}{W}.
\]
The expected sum of any function of $k$-cycle sets is $1/k$ times its
mean on a uniform $k$-subset. Summing and dividing by $W$ proves the claim.
\end{proof}

Apply Lemma~\ref{weighted} conditionally on $\FF$. The target $Q$ has
the same conditional law for every exposure, hence is independent of
$\FF$. Restoring the avoided cycles and changing the denominator from
$W$ to $N$ costs at most $2D/N$. On $W\ge N/2$ use the lemma, and
elsewhere use the distance bound $2$. Lemma~\ref{paths} gives
\begin{equation}\label{macro}
       \E\|P-Q\|_1\le
       \frac{16H_n\E S_2}{N^2}+\frac{6\E D}{N}
       =O((1+\log n)/n).
\end{equation}

\paragraph{Fixed lengths.}
Let $A_j$ count cycles of length $j$ avoiding $v$. For fixed
nonnegative integers $a_1,\ldots,a_b$ put $s=\sum j a_j$.
Write $\fall{x}{k}=x(x-1)\cdots(x-k+1)$. To compute the expected
product of falling factorials, encode the ordered cycles by rooted
cyclic words on the $n-1$ available vertices. Their consecutive pairs,
including the wraparound pairs, must all be distinct arcs. Among the
$(n-1)^s$ assignments of letters, every assignment of distinct vertices
works, so there are $n^s+O_s(n^{s-1})$ valid assignments for $s>0$.
Divide by $\prod_j j^{a_j}$ for the roots. If vertex $i$ occurs $r_i$
times, the prescribed transitions hold with probability
$\prod_i 1/\fall{n}{r_i}=n^{-s}(1+O_s(n^{-1}))$. Thus
\[
               \E\prod_{j\le b}\fall{A_j}{a_j}
                    \longrightarrow \prod_{j\le b} j^{-a_j}.
\]
These factorial moments determine the independent Poisson limit.
For fixed $j$, words meeting $v$ number $O_j(n^{j-1})$ and each valid
word has probability $O_j(n^{-j})$. Hence $C_{\le b}=A_{\le b}$ with
probability tending to one. Since the $A_j$ are $\FF$-measurable,
\eqref{macro} proves the fixed-length assertion of Theorem~\ref{main}.
Sections 4--6 give quantitative results for all lengths. Appendix A proves
the fixed-length limit again by controlling vertex visits during exploration.

\papersection{All cycles confined to a proper union of cosets}
For $U\subsetneq[n]$ let $A_j(U)$ count cycles lying entirely in
$\bigcup_{i\in U} B_i$. Write $m=|U|$, $z=m/n$. Throughout, total variation
is the supremum over events.

\begin{thm}[All lengths]\label{all}
Uniformly over $U\subsetneq[n]$, the full sequence $A(U)=(A_j(U))_{j\ge1}$
satisfies
\begin{equation}\label{tv}
 \TV\big(\law(A(U)),\law(\Zz)\big)=O(1/n),\qquad
 \Zz_j\ \text{independent},\quad \Zz_j\sim\Pois(z^j/j).
\end{equation}
The order is sharp when $m=n-1$.
\end{thm}

The comparison law has a simple sampling rule. The total size
$S=\sum j\Zz_j$ has generating function $(1-z)/(1-zu)$ at $u$, so
$\Prb(S=s)=(1-z)z^s$ for $s\ge0$. Given $S=s$, the counts have the cycle
law of a uniform permutation of $s$ labels. Indeed a count vector $c$ of
size $s$ has probability
\begin{equation}\label{qmass}
                  q(c)=\frac{(1-z)z^s}{\prod_j j^{c_j}c_j!}.
\end{equation}
For $m=n-1$ the mean size is $n-1$. This explains why a fixed-length
calculation alone gives little information about the full vector.

\subsection*{An exact probability}
Suppose $1\le m<n$. Specify a family of disjoint cycles of arcs inside
$U$, consistent with \eqref{routing}. Let $R$ be the $m\times m$ zero-one
adjacency matrix of the arcs used, with row and column sums $r_i$ at
vertex $i$. Put $D_R=\diag(n-r_i)$ and let $J$ be the all-ones matrix.

\begin{lem}\label{det}
The probability that the specified family is exactly the family of
cycles inside $U$ is
\[
              (1-z)\det(I+D_R^{-1}R)
              \prod_{i\in U}\fall{n}{r_i}^{-1}.
\]
\end{lem}
\begin{proof}
The product gives the probability of the specified transitions. Conditional
on them the remaining bijections are independent and uniform. To forbid
further internal cycles use inclusion--exclusion, grouping the terms by
the union of their arcs. For a balanced union with $d_i$ departures at $i$,
the terms run over all local bijections on these arcs, each with probability
factor $\prod_i\fall{n-r_i}{d_i}^{-1}$. If $d_i\ge2$ at any vertex,
swapping two outputs there reverses the sign $(-1)^{\#\mathrm{cycles}}$
and cancels the terms in pairs. For $d_i\le1$ everywhere we have just
vertex-disjoint directed cycles, loops allowed. Their signed expansion is
$\det(I-D_R^{-1}(J-R))$ by the principal-minor formula. Since
$(I+D_R^{-1}R)\ind=nD_R^{-1}\ind$ for the vector of ones,
\[
        I-D_R^{-1}(J-R)=(I+D_R^{-1}R)(I-J/n).
\]
The second factor has determinant $1-z$.
\end{proof}

For a count vector $c$ of total size $s$, fix a permutation $\pi$ on
$[s]$ with these counts. Color its positions independently and uniformly
with $m$ colors, writing $X_i$ for the color of $i$. Let $\HH$ be the
event that the arcs $(X_i,X_{\pi i})$ are all distinct. On $\HH$ they
give $R$ as above, with $r_i$ the color occupancies. Exactly
$\prod_j j^{c_j}c_j!$ colorings represent each family, accounting for
rotations and permutations of cycles of the same length. There is no
rotational ambiguity beyond this factor because all arcs are distinct.
Lemma~\ref{det} and \eqref{qmass} give the likelihood ratio
\begin{equation}\label{ratio}
 \rho(c):=\frac{\Prb(A(U)=c)}{q(c)}
    =\E\left[\ind_{\HH}\det(I+D_R^{-1}R)
                    \prod_i\frac{n^{r_i}}{\fall{n}{r_i}}\right],
\end{equation}
where the integrand is zero off $\HH$. The expectation here is over the
coloring. We only need a lower bound, since
\begin{equation}\label{deficit}
       \TV\big(\law(A(U)),q\big)=\E_{c\sim q}\,(1-\rho(c))_+ .
\end{equation}

\papersection{Cancellation in the likelihood ratio}
When $s$ is of order $n$ and $m=n-1$, the probability of distinct arcs
need not approach one. Its leading exponential factor cancels against
the cost of specifying several transitions at one vertex. We prove the
cancellation by estimating the number of equal-color pairs \emph{after}
conditioning on distinct arcs.

Put $t=\binom{s}{2}$, $f=c_1$ and $e=\binom f2+c_2$. For each unordered
pair $p=\{i,j\}$ of positions write $E_p=\{X_i=X_j\}$ and
$B_p=E_p\cap E_{\pi p}$. Then $\HH$ is the event that no $B_p$ occurs.
With $\beta_p=\Prb(B_p)$, we have
\begin{equation}\label{local}
 \lambda=\sum_p \beta_p=\frac{t}{m^2}
                  +e\left(\frac1m-\frac1{m^2}\right),\qquad
 \eta=\frac{2s}{m^2}+\frac{2(f+1)}m .
\end{equation}
Indeed $\pi p=p$ for precisely $e$ pairs, and otherwise the two
equalities have probability $m^{-2}$ even when they share a position.
The sum of $\beta_p$ over events involving any given position is at most
$\eta$. That position can enter through $p$ or $\pi p$, and belongs to
at most $f+1$ invariant pairs.

\begin{lem}[Conditional pair estimate]\label{collision}
Assume $\eta\le 1/24$ and put $Y=\sum_p\ind_{E_p}=\sum_i\binom{r_i}{2}$.
For an absolute constant $C$,
\[
  \Prb(\HH)\ge \exp\{-(1+C\eta)\lambda\},\qquad
  \E(Y\mid\HH)\ge \frac{t}{m}-2(3+4s/m)\lambda .
\]
\end{lem}
\begin{proof}
We use the induction behind the local lemma \cite[Lemma 5.1.1]{AS}.
For any event $B$ on at most six positions, conditioning on avoidance
of any subfamily of the bad events gives conditional probability at most
$\Prb(B)/(1-12\eta)\le2\Prb(B)$. To see this, induct on the size of the
subfamily. Positivity of its avoidance probability follows by adjoining
the last event and using the preceding bound. First avoid only events
on positions disjoint from $B$, which leaves its probability unchanged.
If any events remain, their conditional union has probability at most
$2\cdot6\eta$ by induction. Division proves the bound. Multiplying the
successive avoidance probabilities and using $\beta_p\le\eta$ proves the
first assertion via $\log(1-x)\ge-x-O(x^2)$ for $0\le x\le1/2$.

For a pair $p$, write $\HH_p=\bigcap_{q:(q\cup\pi q)\cap p=\varnothing} B_q^c$. With $q\sim p$ meaning that $(q\cup\pi q)\cap p\ne
\varnothing$, we have
\[
 \Prb(E_p\mid\HH)\ge \Prb(E_p\cap\HH\mid\HH_p)
 \ge \frac1m-2\sum_{q\sim p}\Prb(E_p\cap B_q).
\]
Here $E_p$ is independent of $\HH_p$, and each intersection in the sum
uses at most six positions. Sum first over $p$ for fixed $q$. The two
equalities in $B_q$ force at most three equal-color pairs. Any other
pair still has equality probability $1/m$ conditional on $B_q$, since
the distinct equivalence classes receive independent colors. At most
$4s$ pairs touch the positions of $B_q$. Summing gives the second bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{all}]
The case $m=0$ is immediate. Put $\GG=\{\max_i r_i\le n/3\}$.
On $\HH\cap\GG$, $M=D_R^{-1}R$ has row and column sums at most $1/2$
and squared Frobenius norm at most $9s/(4n^2)$. Thus $\|M\|_2\le1/2$
in operator norm, and
\begin{equation}\label{detlower}
 \log\det(I+M)\ge -Cs/n^2,\qquad
 \log\prod_i\frac{n^{r_i}}{\fall{n}{r_i}}\ge Y/n .
\end{equation}
For the first inequality, the linear trace is nonnegative and
$|\tr M^k|\le\|M\|_F^2\|M\|_2^{k-2}$ for $k\ge2$ in the logarithmic
series. The determinant is positive by continuity along $I+uM$,
$0\le u\le1$. The second bound follows by summing
$-\log(1-j/n)\ge j/n$.

First let $m\ge n/2$ and $\eta\le1/24$, and suppose $n$ is sufficiently
large. Write $a=s/n$ and $\epsilon=\Prb(\GG^c\mid\HH)$.
Applying the local conditional upper bound to triples of identical colors,
\[
 \epsilon\le
 \frac{\E[\sum_i\fall{r_i}{3}\mid\HH]}{\fall{\lceil n/3\rceil}{3}}
 \le\frac{2\fall{s}{3}}{m^2\fall{\lceil n/3\rceil}{3}}
 \le C a^3/n^2 .
\]
On $\HH$ we have $r_i\le m$ by distinctness of outgoing arcs, so
$Y/n\le s/2$. Jensen's inequality applied to $\ind_{\GG}Y/n$ gives
\[
 \E[\ind_{\GG}e^{Y/n}\mid\HH]
 \ge \exp\{\E[Y\mid\HH]/n-s\epsilon/2\}-\epsilon .
\]
The determinant in \eqref{ratio} is nonnegative on $\HH$ by
Lemma~\ref{det}. Combining these estimates with Lemma~\ref{collision}
yields
\begin{align}
 (1-\rho(c))_+
 &\le \lambda-\frac{t}{mn}
   +C\left(\eta\lambda+(1+a)\frac{\lambda}{n}
           +\frac{s}{n^2}+(1+s)\epsilon\right).
 \label{loss}
\end{align}
In this step we used $1-\exp(-x)\le x$ for $x\ge0$. The leading difference is
\[
     \lambda-\frac{t}{mn}=\frac{t(n-m)}{nm^2}
                  +e(1/m-1/m^2).
\]

Under $q$, $s$ has the geometric law in \eqref{qmass}. In particular
$\E_q t=m^2/(n-m)^2$, and $a$ has uniformly bounded moments of every
fixed order since $\Prb_q(s\ge k)\le e^{-k/n}$. The variables $f,c_2$
are Poisson with means at most one. Thus $\lambda=O(a^2+f^2+c_2)$,
$\eta=O((1+a+f)/n)$, and all products of a fixed number of these bounded-moment variables
are integrable uniformly by H\"older's inequality. In particular
$\E_q[t(n-m)/(nm^2)]=1/(n(n-m))$ and
$(1+s)\epsilon\le C(a^3/n^2+a^4/n)$. Thus the expectation in
\eqref{loss} restricted to $\eta\le1/24$ is $O(1/n)$. The complementary event has
probability $O(1/n)$ by Markov's inequality. This proves \eqref{tv}
in the first range by \eqref{deficit}.

If $1\le m<n/2$, use only the union bound
$\Prb(\HH)\ge1-\lambda$ and \eqref{detlower} for $s\le n/3$. The
deficit is then at most $\lambda+Cs/n^2$. Here
$\E_q e=z^2$, so $\E_q\lambda\le (n-m)^{-2}+m/n^2$.
Also $\E_q s<1$ and $\Prb_q(s>n/3)\le 2^{-n/3}$.
This completes the uniform upper bound.

Finally $A_1(U)\sim\Bin(m,1/n)$. At $m=n-1$ the difference between its
probability of zero and that of $\Pois(m/n)$ has absolute value
$(1+o(1))/(2\mathrm e n)$. This proves sharpness.
\end{proof}

\papersection{Consequences of cutting one coset}
We return to $U=[n]\setminus\{v\}$, $z=1-1/n$, and $A=A(U)$.

\begin{proof}[Completion of Theorem~\ref{main}]
For $b\le n/2$ let $I=\{i:w_i\le b\}$. A cycle meeting $v$ with at
most $b$ arcs must come from a cycle of $T$ contained in $I$.
For a uniform permutation of $n$ labels the probability of any cycle
contained in a fixed $k$-set is $k/n$. Indeed inclusion--exclusion over
collections of such cycles cancels on each union of size at least two
by a transposition, leaving just the singleton terms. Thus the
probability of a short cycle meeting $v$ is at most $\E|I|/n$. For a
uniformly chosen starting arc the chance of returning at each step
through step $b$, given survival, is at most $1/(n-b)$ since at most
$b$ outputs have been used at any vertex. This gives
\begin{equation}\label{hit}
                \Prb(\shortc\ne A_{\le b})\le b/(n-b).
\end{equation}
The bound $O(b/n)$ for $b>n/2$ is automatic.

By Theorem~\ref{all} and the coupling of Poisson variables by adding
independent increments,
\[
  \TV(\law(A_{\le b}),\law(Z_{\le b}))
     \le O(1/n)+\sum_{j\le b}\frac{1-z^j}{j}
     \le O(1/n)+b/n .
\]
Couple the counts maximally using $A$ and fresh randomness independent
of the entire construction of $Q$ and the paths. Since $Q$ in \eqref{macro} is independent of
$\FF$, the coupled Poisson target is independent of $Q$. Equations
\eqref{macro} and \eqref{hit} give \eqref{jointbound}.
\end{proof}

\begin{cor}[Total and short cycle counts]\label{count}
Let $C_j^*,K^*$ denote the counts and total for a uniform permutation of
$N=n^2$ points. For $1\le b\le n$,
\[
 \TV\big(\law(\shortc,K),\law(C_{\le b}^*,K^*)\big)=O(b/n).
\]
In particular $\TV(\law(K),\law(K^*))=O(1/n)$.
\end{cor}
\begin{proof}
For the uniform permutation, mark $n$ points and let $A^*$ count all
cycles missing the marked set. The permutation induced by first return
on the marked points is uniform and independent of $A^*$, by deleting
the successors of marked points and then completing uniformly. Conditional
on the total size $s$ of the avoided cycles, their permutation is uniform
on its support. Its size distribution is
\[
     \Prb\Big\{\sum_j j A_j^*=s\Big\}
       =\frac{\fall{N-n}{s}}{\fall{N}{s}}\frac{n}{N-s}
       \qquad (0\le s\le N-n).
\]
Indeed choose the $s$ unmarked labels, require that they form an
invariant set, and apply the preceding inclusion--exclusion calculation
to the remaining unmarked labels.

For $s\le N/2$ the ratio to the geometric probability $(1-z)z^s$ is
\[
     \frac{N}{N-s}\prod_{i=0}^{s-1}
       \left(1-\frac{in}{(N-i)(N-n)}\right)
     \ge 1-O(s^2/n^3).
\]
The geometric second moment is $O(n^2)$ and its tail beyond $N/2$
is exponentially small. By \eqref{deficit} and the identical conditional
laws given size, $\TV(\law(A^*),\law(\Zz))=O(1/n)$. Hence $A^*$ and $A$
can be coupled to agree with probability $1-O(1/n)$. In both cases
the total count adds to the avoided count an independent uniform
$S_n$ cycle count, which can be taken identical. The short counts agree
with their avoided versions except with probability $O(b/n)$ by
\eqref{hit} and, in the uniform model, a union bound over the $n$
marked points, each of which has uniform cycle length on $[N]$.
\end{proof}

\subsection*{Two independent partitions}
Write $P^{\rm out}$ for the lengths of cycles avoiding $v$, ranked and
divided by their own total $D$, with the zero sequence used when $D=0$.
The two normalizations have the following joint limit.
\begin{thm}\label{twoscale}
For fixed $b$,
\[
 \left(C_{\le b},\frac{K-\log N}{\sqrt{\log N}},P,
              \frac{D}{n},P^{\rm out}\right)
 \righth (Z_{\le b},\,G_0,\,Q,\,E_0,\,Q').
\]
All five entries on the right are independent. Here $G_0$ is standard
normal, $E_0$ is exponential of mean one, and $Q,Q'$ have law $\PD(1)$.
\end{thm}

\begin{proof}
We first record a uniform-permutation fact. For a uniform permutation
of $l$ points, the fixed short counts, the cycle count centered at
$\log l$ and scaled by $\sqrt{\log l}$, and the ranked lengths divided
by $l$ have independent limits $Z_{\le b},G_0,Q$.

To verify the fact, first omit the short counts. Inserting label $j$
either as a new cycle or after a previous label gives the total count
as a sum of independent Bernoulli variables with parameters $1/j$.
Its mean and variance are $\log l+O(1)$ and the bounded-summand central
limit theorem applies. Now remove a fixed number $h$ of cycles by
successively choosing the cycle of the least remaining label. Its
length is uniform on the available sizes and the complement stays
uniform. Coupling each length to the ceiling of a uniform fraction
of the residual size yields the first $h$ stick lengths in the limit.
Under this coupling the residual proportion tends almost surely to
$\prod_{i\le h}(1-U_i)>0$. Thus the residual size diverges
in probability and its logarithm is $\log l+O_{\Prb}(1)$. Conditional
on the removed cycles, the residual central limit theorem gives a
normal limit independent of those $h$ lengths. The expected residual
proportion is at most $2^{-h}$. Letting $h$ grow and sorting proves
the assertion for the total and the ranked lengths.

For a product of short-count falling factorials of orders $a_j$, marking
the cycles removes $d=\sum_{j\le b}j a_j$ labels. The total weight of
the markings in expectation is exactly $\prod j^{-a_j}$ for $l\ge d$,
by counting disjoint directed cycles. Under this weighting the complement
is uniform on $l-d$ labels. Reinsertion changes the ranked partition
by at most $2d/l$ and adds $\sum a_j$ to the total. Thus all mixed
factorial moments against bounded Lipschitz tests of the other two
statistics factor in the limit. Higher factorial moments give uniform
integrability, and the Poisson law is moment determinate. This proves
the stated fact.

Apply Theorem~\ref{all} to replace $A$ by $\Zz$, independently of $T$.
Under the replacement, $S/n$ converges to $E_0$ and, given $S$, the
avoided cycles have uniform permutation counts of size $S$. As
$S\to\infty$ in probability and $\log(S\vee1)=\log n+O_{\Prb}(1)$,
the uniform-permutation fact applies conditionally, giving limits
independent of $E_0$. Indeed the conditional expectation of any bounded
continuous test of the uniform-permutation statistics, normalized at
size $S$, is a bounded sequence evaluated at $S$ and tends in probability
to a constant. The zero-size event has probability $1/n$. The independent permutation $T$ gives another
normal variable and another ranked partition. The two centered counts
add with coefficients $1/\sqrt{2}$ because $\log N=2\log n$.

It remains to compare the actual partition $P$ with the ranked
\emph{unweighted} lengths $P_T$ of $T$ divided by $n$. Conditional on
$\FF$, sampling without replacement as in Lemma~\ref{weighted} gives
\[
 \E\left[\sum_{B\text{ cycle of }T}
       |w(B)-|B|W/n|\,\middle|\,\FF\right]
 \le\sum_{k=1}^n\frac1k\sqrt{\frac{kS_2}{n}}\le 2\sqrt{S_2}.
\]
Hence $\E\|P-P_T\|_1\le(2\E D+2\sqrt{\E S_2})/N=O(n^{-1/2})$
by Lemma~\ref{paths}. Finally use \eqref{hit} for the fixed short
counts. This completes the joint convergence.
\end{proof}

\appendix
\papersection{A second proof by balancing the exploration}
We give a separate route to the fixed-length limit. It shows how a density bound can replace completeness. The argument
does not require the determinant estimate.

\begin{thm}[Dense regular directed graphs]\label{dense}
Let $\mathcal D_n$ have $n$ vertices, at most one arc per ordered pair
(loops allowed), and every in- and outdegree equal to
$d\ge(1/2+\varepsilon)n$, for fixed $\varepsilon>0$. Choose independent
uniform bijections from incoming to outgoing arcs. The ranked cycle
lengths of the successor permutation divided by $nd$ converge in
$\ell^1$ in distribution to $\PD(1)$. If the adjacency matrix $M_n$
satisfies $\tr((M_n/d)^j)\to\tau_j$ for $1\le j\le b$, the first $b$
counts converge jointly to independent $\Pois(\tau_j/j)$ variables
independent of this partition.
\end{thm}

\begin{proof}
We allow prior removal of a balanced set of arcs with at most $a=o(n)$
removed in each direction at any vertex, to accommodate conditioning on cycles. Give each
vertex an independent random ordering of all $d$ outgoing arcs. Whenever
a new incoming arc needs its successor, take the next output from the
corresponding list, skipping deleted arcs. This samples the remaining
bijections by deferred decisions. Start a cycle at a uniform remaining
arc $e$ and follow successors until $e$ is output. Start afresh after
each closure. Count only the outputs, including the closing arc.

Let $k_i$ count the list positions examined at $i$, including skips, and
let $H_j(k)$ count entries with head $j$ in the full prefixes of lengths
$k_i$. Completed cycles are balanced and an unfinished trail has
imbalance at most one per vertex. Skips therefore give
\begin{equation}\label{appbalance}
              |H_j(k)-k_j|\le 2a+1 .
\end{equation}
We claim that with probability tending to one, simultaneously at all steps,
\begin{equation}\label{appspread}
       \max_i k_i-\min_i k_i=O_\varepsilon(\sqrt{n\log n}+a).
\end{equation}

For a common prefix length $t$ the number of entries with head $j$ is
$\Bin(d,t/d)$, since the $d$ incoming arcs come from different lists.
Thus with high probability all these counts differ from $t$ by
$O(\sqrt{n\log n})$ by the binomial tail bound and a union bound.
For sets of vertices $S,T$ and an interval $I$ of list positions, let
$X(S,T,I)$ count arcs from $S$ into $T$ in those positions. For every
fixed $\delta>0$, with high probability simultaneously
\[
 X(S,T,I)\le (1+\delta)|I|\,|S|\,|T|/d+C_\delta n .
\]
Indeed the indicators that specified arcs in one list land in $I$ have
joint success probability at most $(|I|/d)^l$ for any $l$ distinct arcs.
Expanding the exponential moment and multiplying over lists gives
$\E e^{uX}\le \exp((e^u-1)|I||S||T|/d)$ for $u>0$.
Choose $u$ small with $e^u-1\le(1+\delta)u$ and take a union bound over
at most $4^n d^2$ choices. Both estimates hold also for reversed lists.

Take an integer median $m$ of the $k_i$ and let $D_*=\max_i|k_i-m|$.
We may take the maximum on the upper side, since reversing lists and
replacing $k_i$ by $d-k_i$ preserves \eqref{appbalance}. Choose
$\delta>0$ and $\alpha<1$ with
$(1+\delta)/(1+2\varepsilon)<\alpha$. Put
$S=\{i:k_i>m\}$, $T=\{i:k_i>m+\alpha D_*\}$ and
$h=\sqrt{n\log n}+a$. For a maximizing vertex, comparison with the
common prefix $\lfloor m+\alpha D_*\rfloor$ gives
$|T|\ge(1-\alpha)D_*-O(h)$, since each longer list supplies at most one
extra arc to that vertex. For every $j\in T$, comparison with the
common prefix $m$ requires at least $\alpha D_*-O(h)$ extra arrivals.
These must come from $S$ in the next $D_*$ positions. As $|S|\le n/2$,
\[
    (\alpha D_*-O(h))|T|
       \le \frac{1+\delta}{1+2\varepsilon}D_*|T|+C_\delta n .
\]
If $D_*$ exceeds a sufficiently large constant times $h$, the last
two bounds imply $D_*^2=O_\varepsilon(n)$. This proves \eqref{appspread}.

At a cycle start with $M$ arcs left, let $v$ be the tail of the selected
arc $e$. Its rank $R$ among the $d_v$ remaining outputs at $v$ is
conditionally uniform on $[d_v]$ given the history and $e$. At closure
exactly $R$ outputs at $v$ have been used during this cycle. By
\eqref{appspread} the accepted output counts are within
$O_\varepsilon(h)$ of their mean at both endpoints, so
\[
            d_v=M/n+O_\varepsilon(h),\qquad
            L/n=R+O_\varepsilon(h)
\]
for the cycle length $L$. With fresh independent uniform $V$ the
variable $U=(R-V)/d_v$ is uniform conditional on the past. These $U$'s
are independent across cycles, because preceding ranks are determined
at closure. Append fresh uniforms after exhaustion. The estimates are
applied on the high-probability event above without conditioning the
uniforms on that event. Thus $L=UM+O_\varepsilon(nh)$ at each step.
Here a vanishing remainder causes no division by a small residual fraction.
Since $nh=o(nd)$, every fixed number of normalized lengths converges
to the corresponding uniform stick breaks. The residual proportion
after $k$ breaks tends to a product of $k$ independent uniforms, whose
mean is $2^{-k}$. Truncation and sorting prove the partition limit,
uniformly for the permitted deletions.

Finally, rooted closed words of length $j$ number $\tr(M_n^j)$. For
fixed factorial orders $a_j$ and $s=\sum j a_j$, the number of word
tuples with a repeated arc is $O_s(n^{s-1})$, since a repeat forces
at least one equality between distinct positions. Each valid tuple has
probability $d^{-s}(1+O_s(1/d))$. Dividing by $\prod j^{a_j}$ gives
limiting factorial moments $\prod(\tau_j/j)^{a_j}$. Conditioning on a
valid tuple leaves independent uniform bijections after balanced removal
of its arcs. Their uniform partition limit is unchanged on reinserting
$s$ arcs. Mixed factorial moments thus factor against bounded Lipschitz
partition tests, proving independence as in Theorem~\ref{twoscale}.
\end{proof}

For the complete directed graph $M_n/d=J/n$ is a rank-one projection,
so all $\tau_j=1$. The proof uses the density assumption in the strict
inequality defining $\alpha$.

\papersection{Finite identities and an enumeration check}
Taking the empty family in Lemma~\ref{det} gives an exact probability
for every proper subset $U$ of the vertices,
\[
               \Prb(A(U)=0)=1-|U|/n .
\]
In particular, the probability that \emph{every} cycle meets a fixed
coset is $1/n$. The induced permutation $T$ is independent
of this event. Consequently the probability that $F$ is a single cycle is
$1/n^2$, exactly as for a uniform permutation on $N$ labels. At the
other extreme, an involution in \eqref{routing} must send $(i,j)$ to
$(j,i)$, so all local bijections are the identity. The labelings give
exactly $(n!)^n$ destroying involutions, each with $n$ fixed points.
These single-cycle and involution counts also follow by specializing
\cite[Theorems 4.1 and 4.7]{kulik}. The single-cycle case is the classical
Euler-tour enumeration \cite{best} applied to the complete graph with loops.

The accompanying \texttt{check\_destroyer\_cycles.py} checks
Lemma~\ref{det} with rational arithmetic for $2\le n\le4$ and every
$0\le m<n$. It compares the histogram from all $(n!)^m$ choices of
bijections at the allowed vertices with the formula evaluated separately
on every balanced subset of internal arcs and every choice of transitions
on that subset. At $n=4$, $m=3$ the two enumerations agree on all
$844$ families across $13\,824$ choices of bijections.

A second test, \texttt{check\_completions.py}, fixes the transitions on
a balanced internal support $R$. Let $h(R)$ count completions on $U$ with
no further internal cycles. Classifying all completions by their full
internal cycle support $B$ gives
\[
 \prod_{i\in U}(n-r_i)! =
 \sum_{B\supseteq R} h(B)\prod_{i\in U}(b_i-r_i)! ,
\]
where the sum is over balanced supports and $b_i$ are the degrees in $B$.
Indeed on $B\setminus R$ every remaining internal transition must be
paired within that difference. Solving in descending order of support
size gives an independent count. All $10\,091$ tested counts agree with
Lemma~\ref{det}, including all $2\,432$ balanced supports on four
vertices for each of $n=5,10,11,32$. Both scripts are in \texttt{anc/}.

\paragraph{Provenance.}
Christopher D. Long directed this project. OpenAI ChatGPT developed the
arguments, wrote the manuscript and the verification programs, and
assisted with the audit and literature search. The exact computations
check finite identities. The limit theorems rely on the proofs above.

\end{document}